\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=28mm,top=25mm,bottom=26mm]{geometry}
\usepackage{xcolor,needspace,booktabs,tikz}
\definecolor{ink}{HTML}{194560}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={Three divisors and the distribution of primes in arbitrary residue classes},
pdfauthor={Brice Pouly}]{hyperref}
\allowdisplaybreaks[1]
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\ind}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\subsect}[1]{\par\Needspace{3.5\baselineskip}\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\arp}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{\detokenize{#1}}}}
\newcommand{\abs}[1]{\left|#1\right|}
\newcommand{\norm}[1]{\left\|#1\right\|}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\ov}{\overline}
\newcommand{\wh}{\widehat}
\newcommand{\cD}{\mathcal D}
\newcommand{\cT}{\mathcal T}
\newcommand{\cE}{\mathcal E}
\newcommand{\cM}{\mathcal M}
\newcommand{\cI}{\mathcal I}
\newcommand{\cL}{\mathcal L}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\rad}{\operatorname{rad}}
\newcommand{\PP}{\mathbb P}
\newcommand{\st}{\sideset{}{^*}\sum}
\newcommand{\gap}{\mathrel{\prec}}

\newcommand{\T}{\R/\Z}
\makeatletter
\renewcommand*\l@section{\vskip2.8pt\@dottedtocline{1}{0pt}{1.8em}}
\makeatother

\begin{document}
\begin{center}
{\LARGE\bfseries Three divisors and the distribution of primes\\[4pt]
in arbitrary residue classes\par}
\vspace{11pt}
{\large Brice Pouly\par}
\vspace{5pt}
{\small Research and writing with substantial assistance from OpenAI language models.\par}
\end{center}
\begin{abstract}
Let $0<\delta<1/674$ be fixed and put $Y=X^{1/2+\delta}$.
We prove a Bombieri--Vinogradov estimate for an explicit family
of moduli up to $Y$. The residue class and the endpoint up to $X$
may be chosen separately for each modulus. The sum of the
absolute errors saves any power of the logarithm. We prescribe
the sizes of a prime, a second factor with one or two
prime factors of restricted sizes, and a third divisor.
The cofactor is unrestricted. The family has positive lower density
in every $(cY,Y]$ for fixed $0\le c<1$. At $Y=X^{0.5011}$
we obtain a lower bound of $2\%$ and at $Y=X^{0.5014}$
a lower bound of $0.18\%$.

The proof uses two estimates for products near the square root.
When the longer variable exceeds the modulus by a power, we
return part of a matrix product to the original operator estimate.
A spanning tree bounds the number of frequencies contributing to
a rational equality in the remaining trace. For more evenly
matched products we use a fourth moment of short Kloosterman sums,
averaged over the multiplier and the additive twist. We prove it
on the Fourier side and apply it at four positions of a cycle.
\end{abstract}
\tableofcontents
\clearpage
\section{The choice of residue class}\label{sec:classes}

Suppose a modulus $\ell\le X^{0.5011}$ can be written as
$pP d k$ with $p,P$ prime and
\begin{equation}\label{eq:box}
 \begin{split}
 X^{0.007}\le p\le X^{0.009},\qquad
 X^{0.014}\le P\le X^{0.016},\qquad
 X^{0.084}\le d\le X^{0.094}.
 \end{split}
\end{equation}
We will estimate the distribution of primes up to $X$ for all
these moduli together, allowing a different worst residue class
for each $\ell$. The factor $k$ can itself be a large prime.
For $\ell$ near $X^{0.5011}$ we have
$\log(pPd)<\tfrac14\log\ell$ for all large $X$.

For $\ell\ge1$ put
\[
 E(f;X,\ell)=\max_{(a,\ell)=1}\ \max_{0\le y\le X}
 \abs{\sum_{n\le y}f(n)
     \left(\ind_{n\equiv a\bmod\ell}
                -\frac{\ind_{(n,\ell)=1}}{\varphi(\ell)}\right)} .
\]
We take $f$ to be the von Mangoldt function $\Lambda$ or the
indicator $\ind_\PP$ of the primes. We seek a family $\cD$
of moduli up to $Y$ for which
\begin{equation}\label{eq:prime}
          \sum_{\ell\in\cD}E(f;X,\ell)\ll_A X(\log X)^{-A}
                     \qquad(A>0).
\end{equation}
The Bombieri--Vinogradov theorem \cite{Bomb,Vino,IK} gives
this for all $\ell\le X^{1/2}(\log X)^{-B(A)}$.
Elliott and Halberstam \cite{EH} conjectured that one can
take all moduli up to $X^\theta$ for every fixed $\theta<1$.
We ask how far one can go by prescribing just three factors
of the modulus as in \eqref{eq:box}.

\begin{thm}\label{th:family}
Fix $0<\delta<1/674$ and $\eta>0$. Put $Y=X^{1/2+\delta}$.
Let $\cD=\cD(X,\delta,\eta)$ consist of all positive integers
$\ell\le Y$ with a factorisation
\[
 \ell=pP d k,\qquad p\text{ prime},\qquad P,d,k\ge1 .
\]
Write $\alpha=\log_X p$, $\gamma=\log_X P$,
$v=\alpha+\gamma$ and $w=\log_X d$. Require
\begin{align}
  \alpha>6\delta,\qquad \gamma>12\delta,\qquad
     v\le24\delta,\qquad 17v+31\delta&<1/2,\label{eq:pair}\\
  1/10+4\delta-v<w&<1/10-3\delta+(\alpha-\gamma)/5 .
       \label{eq:third}
\end{align}
Require also $\log_X p'>6\delta$ for every prime $p'\mid P$.
In this last condition and in each strict inequality of
\eqref{eq:pair} and \eqref{eq:third} require a gap of
at least $\eta$.
Then \eqref{eq:prime} holds for both functions, with the
implied constant also depending on $\delta$ and $\eta$.
\end{thm}

The factor $P$ is prime or a product of two primes,
counted with multiplicity, since $v\le24\delta$.
In particular the box \eqref{eq:box} works with $\eta=10^{-6}$.
The largest lower endpoint for $w$ in that box is $0.0834$,
the smallest upper endpoint is $0.0949$, and $17v+31\delta$
is at most $0.4591$. Divisors of $d$ and $k$ may also
divide $pP$. We count each modulus once.

To see the extra choice allowed for $P$, take primes $p,q_1,q_2,d$
with respective exponents close to $0.008,0.007,0.007,0.09$,
and take $k$ prime so that $Y/2<\ell\le Y$ at the same
level $0.5011$. With $P=q_1q_2$ this works even though none
of the prime factors can play the role of $P$ in \eqref{eq:box}.

\begin{thm}\label{th:density}
For every $\delta$ as in Theorem~\ref{th:family} and
all sufficiently small fixed $\eta>0$ the lower density
\[
   \liminf_{X\to\infty}
      \frac{\#\{\ell\in\cD:cY<\ell\le Y\}}{(1-c)Y}
\]
is positive for every fixed $0\le c<1$. For $\eta=10^{-6}$
it exceeds the entries in the second row at the levels indicated.
\begin{equation}\label{eq:table}
\begin{array}{c|rrrrrr}
 \log_X Y&0.5011&0.5012&0.5013&0.5014&0.50145&0.50148\\ \hline
 \text{lower bound}&2\%&1.5\%&0.75\%&0.18\%&0.03\%&0.0003\%
\end{array}
\end{equation}
\end{thm}

For instance, take $c=1/2$ and $Y=X^{0.5011}$. On more than
two per cent of the integers in this interval we have
$E(f;X,\ell)\le (X/\ell)(\log X)^{-A}$, for any fixed $A>0$
and sufficiently large $X$. Indeed \eqref{eq:prime} with
$2A$ allows $O_A(Y(\log X)^{-A})$ exceptions within $\cD$.
We prove the bounds in the table using only prime $P$,
allowing its size to depend on that of $p$.
The smaller box \eqref{eq:box} illustrates the divisor conditions.
Prime moduli lie outside the family.

\subsect{When do the two short factors matter?}
The reduction to products gives, among other sums, a convolution
of sequences on two intervals of lengths $N,M$ with $NM=x$,
where $x=X^{1+o(1)}$. Consider moduli of size $x^{1/2+\delta}$.
The role of $p$ and $P$ is easiest to see by writing
the shorter length as $x^{1/2-\beta}$.
For $\beta$ just above $\delta$ the longer interval still
contains many complete periods of the modulus. We can
let $p$ vary and keep the rest of the modulus fixed.
An estimate with one varying prime will take us to within
an arbitrarily small fixed power of the point $\beta=\delta$.

For $0\le\beta\le\delta$ neither interval is longer than
the modulus. Here we vary $pP$ together. We use a
matrix in which the first index of a block determines
the congruence at the second index and conversely.
After Poisson summation in an eighth power, a congruence
constrains six of the eight frequencies on one side.
The other two provide a multiplier in a fourth moment.
The longer of the two original intervals goes on the
side with the six constraints. This puts the longer
\emph{Fourier} sum in the fourth moment.

The estimates require $v>18\delta$ and $17v+31\delta<1/2$.
These inequalities explain $1/674$ in the theorem, since
$2(17\cdot18+31)=674$. The third factor $d$ allows the
use of existing estimates once $\beta$ exceeds $3\delta$
by a small fixed amount. In Section~\ref{sec:primes} the
cuts will use the actual size of each group of moduli.

\subsect{Comparison and dependencies}
Maynard \cite[Theorems~1.1--1.3]{May} studies uniform classes
above the square root. His first theorem has an error term
proportional to the excess in the exponent, his second fixes
the class on a factor as the other factor varies, and his third
uses a minorant. We use his estimate for a convolution
with three smooth factors \cite[Proposition~5.4]{May}.
For a fixed nonzero class see, for example,
\cite{BFI,BFIerr,MayI,LiMulti}. Li \cite[Theorem~1.1]{LiFixed}
announces a positive excess for that problem with all moduli.
Taking the maximum inside the sum in \eqref{eq:prime}
allows the projection of the class to a common factor
of several moduli to vary among those moduli.

For this maximum, Myung \cite[Theorems~1.6 and 1.7]{Myung}
announces level $0.501$ for $X^{0.00006}$-smooth moduli
and levels $0.50005$ and $0.5002$ for two families with
four prescribed primes and a cofactor. The level $0.5015$ in
\cite[Theorem~1.7(4)]{Myung} concerns a smooth balanced
fourfold convolution. The $X^{0.00006}$-smoothness hypothesis
in his prime result excludes every modulus in \eqref{eq:box}.
At the levels in \eqref{eq:table} our condition on $p$
excludes all such smooth moduli.

Earlier work \cite[Theorems~1.1 and 1.2]{Div}
gave a lower density exceeding $43\%$ at level $0.50001$
and a level of $0.500225$ with two prescribed divisors
of arbitrary arithmetic structure. Here we obtain larger
exponents with different conditions and smaller guaranteed
proportions. We use \cite[Proposition~2.1]{Div} for the
products away from the centre. We also use the reduction
to products and the convolution estimate below the square
root in \cite[\S7]{Bal}. These preprints are inputs to the
proof. For products of two primes of suitably unequal sizes
one can treat all moduli in other ranges
\cite{Sampling,Step}. Such estimates leave the product of two
intervals of equal length untreated.

Section~\ref{sec:products} states the two local estimates.
Sections~\ref{sec:residual} and~\ref{sec:tree} prove the first.
For the second, Section~\ref{sec:dual} gives the estimates
for short sums. Sections~\ref{sec:crossing}--\ref{sec:four}
adapt the crossing and determinant arguments of
\cite[\S\S2,4,5]{Bal} and \cite[\S\S8--10]{Div}.
We include the proofs with the new parameters. After the
return to primes, Section~\ref{sec:density} counts moduli
by selecting prime divisors in a specified order.

\section{Two estimates with one factor of the modulus fixed}\label{sec:products}

Write $e(z)=\exp(2\pi i z)$, $e_v(z)=e(z/v)$ and
$n\sim N$ for $N<n\le2N$. A star on a residue sum restricts
it to units. Fractions in a modular phase or congruence
use inverses modulo the indicated modulus. Our transform
on the real line is $\wh\chi(y)=\int_\R\chi(x)e(-xy)\dd x$.
We write $\tau$ for the number of positive divisors.

Let $q\ge1$ be fixed during the summation, and let $\cT$
be a set of squarefree $t\sim R$ coprime to $q$. We call
$t$ a label. For each label fix units $a_t\bmod t$ and
$b_t\bmod q$. For $p\mid t$ set
\[
  C_{p,a_t}(m,n)=\ind_{mn\equiv a_t\bmod p}
                    -\frac{\ind_{p\nmid mn}}{p-1},
       \qquad C_t(m,n)=\prod_{p\mid t} C_{p,a_t}(m,n).
\]
We estimate
\begin{equation}\label{eq:S}
 S=\abs{\sum_{t\in\cT} c_t
      \sum_{\substack{n\sim N,\ m\sim M\\mn\equiv b_t\bmod q}}
           \alpha_n\beta_m C_t(m,n)}
\end{equation}
for arbitrary complex coefficients of modulus at most one.
The two sequences are common to the labels. The $c_t$
allow an absolute value at each label and both classes
may be chosen independently for each $t$. For composite $t$
the product of the differences extracts only the characters
of conductor $t$ in this factor of the modulus. We return
to the usual discrepancy in Section~\ref{sec:primes}.

In Sections~\ref{sec:products}--\ref{sec:four}, $R$ tends
to infinity. The notation $U\gap V$ means
$U\le R^{-\kappa}V$ for a fixed $\kappa>0$. We call $\kappa$
a margin. All estimates are uniform for prescribed positive
lower bounds on these margins and prescribed polynomial
size bounds in $R$. In particular the exponents in power
savings may depend on these bounds. Factors $R^{o(1)}$ in
upper bounds may be replaced by $O_\xi(R^\xi)$ for every
fixed $\xi>0$. We assume $q,N,M\le R^{C}$ with fixed $C$.

\begin{prop}\label{prop:tree}
Let all the labels be prime. Put
\[
  K=N/q,\qquad L=M/q,\qquad H_0=R^2/L .
\]
Suppose
\begin{equation}\label{eq:treecond}
  R^{23}\gap q,\quad 1\gap K\gap R,\quad
  1\le H_0\gap R,\quad (H_0/K)^3\gap R .
\end{equation}
Then $S\gap MN/q$.
\end{prop}

The condition $H_0\gap R$ says $M\gg qR$ with a power
margin. For a numerical reading, take $NM=x$, $qR=x^{1/2+\delta'}$,
$R=x^r$ and $N=x^{1/2-\beta}$ with $0\le\delta'<\beta$.
Then $K=x^{r-\delta'-\beta}$ and $H_0=x^{r+\delta'-\beta}$.
It suffices to have fixed gaps in
\[
   \delta'<\beta<r-\delta',\qquad 6\delta'<r,\qquad
                   24r<1/2+\delta'.
\]
Here and below the gaps in exponents in base $x$ are uniform
when $r$ ranges over a fixed compact subinterval of $(0,1)$.

\begin{prop}\label{prop:cross}
Let $0\le u\le1/18-\kappa$ for some fixed $\kappa>0$.
Suppose
\begin{equation}\label{eq:qsize}
        R^{16+32u}\gap q,\qquad
        R^{6u}\gap p\quad(p\mid t,\ t\in\cT)
\end{equation}
and suppose that each $t$ has a divisor $E$ with
\begin{equation}\label{eq:E}
                      R^{12u}\gap E\gap R^{1-6u}.
\end{equation}
For sufficiently small fixed $\eps>0$ in terms of the
margins and $C$, assume
\begin{equation}\label{eq:orient}
 \begin{split}
 R^{1-u-\eps}&\le K_N=N/q\le R^{1+\eps},\\
 R^{1-2u-\eps}&\le K_M=M/q\le R^{1-u+\eps}.
 \end{split}
\end{equation}
Then $S\gap\sqrt{MN}\,R^{1-u}$.
\end{prop}

For the second proposition take $N=x^{1/2+\beta}$ and
$M=x^{1/2-\beta}$, reversing their roles in the preceding
example. At $qR=x^{1/2+\delta'}$ with $\delta'\ge0$ put
$u=\delta'/r$. The ranges in \eqref{eq:orient} cover
$0\le\beta\le\delta'+\eps r$. Now
$\sqrt{MN}\,R^{1-u}=MN/q$. The condition on $q$ asks
for $17r+31\delta'<1/2$ with a margin. If $t=pP$,
we can use $E=P$ as soon as the exponents of $p$ and
$P$ exceed $6\delta'$ and $12\delta'$ respectively and
each prime factor of $P$ has exponent exceeding $6\delta'$,
all with margins. These are the scales in
\eqref{eq:pair} at the upper end of our range.

\subsect{Two uses of the same residue}
In both proofs Cauchy--Schwarz removes $\beta_m$.
In Proposition~\ref{prop:tree}, Poisson summation in $m$
leads to a matrix with a phase in the inverse of a common
residue $w\bmod q$. Its coefficient is a sum of fractions
with small prime denominators. In Proposition~\ref{prop:cross}
we change the indexing before Poisson summation. The
resulting coefficient depends on the arbitrary $b_t$.
There we keep the dependence on $w$ long enough to average
an additive twist in a fourth moment.

We use the Weil bound for Kloosterman sums, in the form
\begin{equation}\label{eq:Weil}
 \frac1q\abs{\st_{w\bmod q}e_q(Aw+B/w)}
             \le\frac{\tau(d)}{\sqrt d},\qquad
                     d=\frac q{(A,B,q)} .
\end{equation}
Indeed reduce to modulus $d$, using $\varphi(q)/q\le
\varphi(d)/d$, and apply \cite[Lemma~10.4]{May}.

\section{Returning a frequency to the same matrix}\label{sec:residual}

We start the proof of Proposition~\ref{prop:tree}.
Let $\psi,\chi$ be nonnegative smooth functions supported in
$[1/2,3]$ and equal to one on $[1,2]$. By Cauchy--Schwarz,
\[
 S^2\ll M\sum_m\psi(m/M)
     \abs{\sum_t c_t\!
       \sum_{\substack{n\sim N\\mn\equiv b_t\bmod q}}
                  \alpha_n C_t(m,n)}^2 .
\]
Our target for the sum of squares is a power saving over
$MN^2/q^2=qLK^2$. For labels $t,v$ in the square, write
\[
  m\equiv 1/w,\qquad n\equiv b_t w,\qquad
                   n'\equiv b_v w\pmod q ,
             \qquad w\in(\Z/q\Z)^\times .
\]

\subsect{The diagonal and the zero frequency}
For $t=v$ and both class indicators at $t$, we have
$n=n'$ because $qt>N$ and $n\equiv n'\bmod qt$.
There are $O(L/R)$ possible $m$ for each $n$ since $R\gap L$.
With one class indicator and one subtracted mean, there is
an extra factor $O(1/R)$ and we can use all $O(K^2)$
pairs in each $w$ fibre. With two means, the bound is again
$O(L/R^2)$ per pair. Summing over $w,t$ gives
$O(qL(K+K^2/R))$, which suffices by \eqref{eq:treecond}.

For $t\ne v$ both $t\nmid n$ and $v\nmid n'$ are necessary.
Apply Poisson summation in $m$ modulo $qtv$. The frequency
zero vanishes because each local difference has mean zero.
Truncate to $0<|h|\le H=H_0R^\eps$ with $\eps>0$ small
enough to retain the strict margins in \eqref{eq:treecond}.
This incurs an error smaller than any fixed negative power
of $R$ by rapid decay. Since $H\gap R$, the sum in $m$
up to this error is
\begin{equation}\label{eq:firstPoisson}
 \frac{L}{tv}\sum_{0<|h|\le H}\wh\psi\left(\frac{hL}{tv}\right)
 e_q\left(\frac h{tvw}\right)
 \left(e_t\left(\frac{ha_t}{qvn}\right)+\frac1{t-1}\right)
 \left(e_v\left(\frac{ha_v}{qtn'}\right)+\frac1{v-1}\right).
\end{equation}
The terms with at least one of the two fractions $1/(t-1)$,
$1/(v-1)$ together cost $O(qLK^2H/R)$ after summation.
We remove them before multiplying any matrices.

\subsect{Enlarging the index set}
For each $w$ use all pairs $(t,n)$ with $t\in\cT$,
$n\equiv b_t w\bmod q$ and $N/2\le n\le3N$.
Define a permutation of the residues modulo $t$ by
\[
  \phi_t(n)=
  \begin{cases}a_t/(qn)\bmod t,&t\nmid n,\\0,&t\mid n.\end{cases}
\]
In particular we retain the zero residue, although the
vectors from \eqref{eq:firstPoisson} will vanish on it.
For $T\ge1$ and arbitrary coefficients $|d_{t,v,h}|\le1$
independent of $w$, define a matrix $A_T(w)$ with zero
blocks at $t=v$ and other entries
\begin{align}
 A_T(w)_{tn,vn'}={}&\frac{\chi(n/N)\chi(n'/N)}{RK}
    \sum_{0<|h|\le T} d_{t,v,h}\,
    e_q\left(\frac h{tvw}\right)
    e_t\left(\frac{h\phi_t(n)}v\right)
    e_v\left(\frac{h\phi_v(n')}t\right).\label{eq:matrix}
\end{align}
The dependence on the coefficients will be understood.
Set
\[
       a(T)=\sup_{\mathbf d}\frac1q
                  \st_{w\bmod q}\norm{A_T(w)}_{\op} .
\]
It suffices to show $a(H)\gap1$. Indeed the factors
$R^2\wh\psi(hL/(tv))/(tv)$ in \eqref{eq:firstPoisson}
can be absorbed into the coefficients up to a constant.
Each vector has norm $O(\sqrt{RK})$ since $K\ge1$, and the
normalisation of \eqref{eq:matrix} costs another $RK$.
Thus the remaining contribution is
$\ll q(L/R^2)(RK)^2a(H)=qLK^2a(H)$.
The original coefficients $c_t$ can be put in the vectors.
We allow the larger class of coefficients in \eqref{eq:matrix}
for the next step.

\subsect{An intermediate index}
We work with $T$ any fixed multiple of $H$.
Form $A_T(w)^* A_T(w)$, with outer labels $v,z$
and intermediate label $t$ different from both.
Rename the signed frequencies on the conjugated and
unconjugated entries so that their phases have numerators
$h,-j$, respectively. For each $t,h,j$ the remaining
coefficient is bounded by one and independent of $w$.
In addition to the two outer cutoffs and $1/(R^2K)$
the entry with outer integers $n',n''$ has factors
\begin{equation}\label{eq:path}
 e_q\left(\frac{hz-jv}{tvzw}\right)
 e_v\left(\frac{h\phi_v(n')}t\right)
 e_z\left(\frac{-j\phi_z(n'')}t\right)
 F_t\left(w,\frac{hz-jv}{vz}\right),
\end{equation}
where
\[
 F_t(w,b)=\frac1K\sum_{n\equiv b_t w\bmod q}
                          \chi(n/N)^2 e_t(b\phi_t(n)).
\]
Separate the terms with $hz-jv=0\bmod t$.
Then $F_t(w,0)=\int\chi^2+O_D(K^{-D})$ for every $D>0$
by Poisson summation with period $q$. This uses the
added zero residues. As $1\gap K$ and all sizes are
polynomial, the errors in operator norm are $O(R^{-50})$
on taking $D$ large.

If $v=z$, this condition forces $h=j$ since $2T<R$.
In the $v$ block the outer two phases now have opposite
coefficients $\lambda=h/t\bmod v$. Each $\lambda$ occurs
$O(T)$ times since for each $h$ the prime $t$ is fixed
modulo $v$ and $t\sim R$. The values $\phi_v(n')$ in the
fibre are distinct, since $K\gap R$. The block is therefore
a restriction, with bounded diagonal cutoffs, of a Fourier
matrix times a diagonal matrix times its adjoint, all divided
by $R^2K$. The unnormalised Fourier matrix has norm $\sqrt v$,
so the norm of the block diagonal part is $O(T/(RK))$.

If $v\ne z$, put $hz-jv=lt$. Then $l\ne0$, since
$hz=jv$ would give $v\mid h$, and $|l|\le4T$. Furthermore
\[
      h/t=l/z\bmod v,\qquad -j/t=l/v\bmod z.
\]
For fixed $v,z,l$ there are $O(T)$ triples $h,j,t$.
Indeed for each $h$ the congruence $lt\equiv hz\bmod v$
leaves $O(1)$ possibilities for $t$, after which $j$ is
determined. The phase in \eqref{eq:path} now has the exact
form in \eqref{eq:matrix} with frequency $l$ and labels
$v,z$. After summing the coefficients, this part is a
constant times $(T/R)A_{4T}(w)$ with new admissible
coefficients. The simultaneous dependence on $v,z$ is
why we allowed general coefficients in \eqref{eq:matrix}.

\subsect{The remaining trace}
Let $B_T(w)$ denote the remaining part of $A_T^*A_T$,
where $hz-jv\ne0\bmod t$. It is Hermitian since the
condition is invariant under interchanging the endpoints
and conjugating. By Cauchy--Schwarz in $w$, followed by
$\norm{B_T}_{\op}^4\le\tr B_T^4$ and H\"older's inequality,
\begin{equation}\label{eq:rec}
 a(T)^2\ll\frac{T}{RK}+\frac TR a(4T)
    +\sup_{\mathbf d}
       \left(\frac1q\st_{w\bmod q}\tr B_T(w)^4\right)^{1/4}
        +O(R^{-50}).
\end{equation}
The next section bounds the trace using just the nonzero
residues at the four intermediate indices.

\section{A spanning tree for the rational equality}\label{sec:tree}

\subsect{Three bounds for one fibre}
Regard $F_t(w,b)$ as a function on all residues $w\bmod q$.
We use its Fourier coefficients with the average
normalisation, so that
$F_t(w,b)=\sum_{\lambda\bmod q}\wh F_t(\lambda,b)e_q(\lambda w)$.
For $b\ne0\bmod t$ we have
\begin{equation}\label{eq:fibre}
 \sum_\lambda\abs{\wh F_t(\lambda,b)}\ll\frac{\sqrt R}K,\qquad
 \frac1q\sum_w\abs{F_t(w,b)}^2\ll\frac1K,\qquad
 \max_w\abs{F_t(w,b)}\ll\min(1,\sqrt R/K).
\end{equation}
Indeed, by Poisson summation the term of index $j\in\Z$
has frequency $j b_t/t\bmod q$ and coefficient
\[
  \wh{\chi^2}(jK/t)\frac1t
          \sum_{n\bmod t}e_t(b\phi_t(n)+jn/q).
\]
The complete sum consists of one term from zero and a
Kloosterman sum. Its absolute value is $O(\sqrt R)$
by \eqref{eq:Weil}. Summing the absolute values gives the
first bound. The indices $|j|<q/2$ give distinct frequencies,
and all other terms have negligible total mass. Parseval
gives the second bound. The last follows from the first and
the trivial bound. For $b=0\bmod t$ we have Fourier mass
$O(1)$ by Poisson summation with just the period $q$.

\subsect{When the rational number is nonzero}
Expand the fourth power trace in \eqref{eq:rec}. Its eight
labels $t_1,\ldots,t_8$ alternate between outer and intermediate
positions, with consecutive labels distinct and indices cyclic.
Write $h_i$ for the signed frequency on the step from $t_i$
to $t_{i+1}$. Each satisfies $0<|h_i|\le T$. Summing the eight
integer variables absorbs all the factors $1/K$ in the eight
entries of \eqref{eq:matrix}. Thus, with weight $R^{-8}$
and coefficients of modulus at most one independent of $w$,
we are averaging
\begin{equation}\label{eq:walk}
   e_q\left(\frac1w\sum_{i=1}^8\frac{h_i}{t_i t_{i+1}}\right)
   \prod_{i=1}^8 F_{t_i}(w,z_i),\qquad
   z_i=\frac{h_{i-1}}{t_{i-1}}+\frac{h_i}{t_{i+1}}\pmod{t_i}.
\end{equation}
At each of the four intermediate positions $z_i\ne0\bmod t_i$
by the definition of $B_T$.

Take the coefficient of $1/w$ first in $\Q$ and write
\[
        \sum_{i=1}^8\frac{h_i}{t_i t_{i+1}}
                  =\frac{J}{\prod_{i=1}^8 t_i},
                \qquad J\in\Z,\quad |J|\ll TR^6 .
\]
For $J\ne0$ expand all the $F$'s in $w$.
The denominator in this rational expression is a unit
modulo $q$, so \eqref{eq:Weil} bounds the average of each
phase by $\tau(q)(|J|/q)^{1/2}$. The total contribution is
\begin{equation}\label{eq:nonzero}
 \ll R^{o(1)}T^8\max(1,\sqrt R/K)^8
                 (TR^6/q)^{1/2}\gap1.
\end{equation}
Indeed $T\gap R$, $T\sqrt R/K\gap R$ by $(T/K)^3\gap R$,
and $R^{23}\gap q$. The maximum with one allows for the
zero residues at outer positions.

\subsect{When the rational number is zero}
Fix a pattern of equalities among the labels. If a prime $p$
occurs only once, say at $i$, multiplying the rational equality
by $p$ and reducing modulo $p$ gives $z_i=0\bmod p$.
All the nonincident terms disappear. Thus all four intermediate
positions carry repeated labels. If $D$ is the number of
distinct labels then $D\le6$. Indeed a group of $r\ge2$
equal labels accounts for at most $r\le2(r-1)$ intermediate
positions and the sum of $r-1$ over the groups is $8-D$.

For fixed primes identify equal labels in the closed walk.
The resulting multigraph is connected and has no loops.
Fix a spanning tree and choose the $9-D$ frequencies on the
other edges freely. At a leaf $p$ of the tree, multiply
the equality by $p$ and reduce modulo $p$. Precisely one
incident frequency is still unknown. Its coefficient is
invertible, and $2T<R$ makes the frequency unique if it
exists. Remove this edge from the tree and continue, keeping
its known contribution in all subsequent equations. Hence
there are $O(T^{9-D})$ possible frequency lists. Parallel
edges cause no loss.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.28cm,y=0.9cm,thick,
  v/.style={circle,fill=white,draw=ink,minimum size=18pt,inner sep=1pt}]
\foreach \x/\y/\n in {0/0/a,1/1/p,2/0/b,3/1/q,4/0/c,2/-1/d}{
 \node[v] (\n) at (\x,\y) {$\n$};}
\draw[ink,very thick] (a) to[bend left=22] (p);
\draw[ink,very thick] (b)--(p) (b)--(q);
\draw[ink,very thick] (c) to[bend left=23] (q);
\draw[ink,very thick] (d)--(q);
\draw[dashed] (a) to[bend right=22] (p);
\draw[dashed] (c) to[bend right=23] (q);
\draw[dashed] (d)--(p);
\node[anchor=west,align=left] at (4.7,0.42) {Walk $a,p,b,q,c,q,d,p,a$};
\node[anchor=west,align=left] at (4.7,-0.36) {Prescribe the three dashed edges.};
\end{tikzpicture}
\caption{A walk with six labels. The four intermediate positions
carry $p,q,q,p$. The solid edges form a spanning tree. Starting
at $a,c,d$ leaves the path $p,b,q$.}\label{fig:tree}
\end{figure}

There are $O(R^D)$ choices for the primes. Use the second
bound of \eqref{eq:fibre} at two intermediate positions
by Cauchy--Schwarz and its last bound at the other two.
The outer positions cost $O(1)$ each. This works even if
the two positions in Cauchy--Schwarz carry the same prime.
Each pattern contributes at most a constant times
\begin{equation}\label{eq:zero}
 \frac{T^{9-D}}{R^{8-D}}\frac1K\min(1,R/K^2)
      \le \frac{T^3}{R^2}\frac R{K^3}
      =\frac{(T/K)^3}{R}\gap1 .
\end{equation}

\subsect{Iteration}
Together \eqref{eq:nonzero} and \eqref{eq:zero} prove
that for each fixed $j\ge0$,
\[
 a(4^jH)^2\ll_j R^{-c}\big(1+a(4^{j+1}H)\big)
\]
for a fixed $c>0$ independent of $j$. All power margins
can be decreased once, since a fixed dilation changes none
of the exponents. The row and column sums of absolute
entries give $a(4^jH)\ll_j R$. Start with this bound at
a fixed $j$ with $2^{-j}<c/4$ and iterate backwards.
An exponent $b$ becomes $(\max(0,b)-c)/2$ at each step.
This gives a strictly negative exponent at $H$ and proves
Proposition~\ref{prop:tree}.

\section{A fourth moment on the Fourier side}\label{sec:dual}

We prepare for Proposition~\ref{prop:cross}. In this section
$D$ is squarefree. For a prime $p$ set
\[
 L_p(z)=\frac{\ind_{p\nmid z}}{\sqrt p}
   \left(\st_{a\bmod p}e_p(a+z/a)-\frac1{p-1}\right),
       \qquad L_D(z)=\prod_{p\mid D}L_p(z).
\]
The product evaluates each factor at the reduction of $z$.
For $x$ a unit modulo $D$, $H\ge1$ and $\theta\in\T$ put
\[
 G_x(\theta)=\frac1H\sum_{k\in\Z} W(k/H)L_D(xk)e(k\theta),
                       \qquad W=\wh\psi ,
\]
where $\psi$ is a fixed smooth function of compact support.
Here $x$ denotes a multiplier and $D,H$ are polynomially
bounded in $R$. We will use the smoothness of this particular
weight to control all lengths in a single estimate.

\begin{lem}\label{lem:four}
With $U=1+D/H$ we have
\begin{equation}\label{eq:m4}
 \frac1{\varphi(D)}\st_{x\bmod D}\int_\T |G_x(\theta)|^4\dd\theta
    \ll R^{o(1)}D^{-2}(U^2+U^4/D)
    \ll R^{o(1)}(D^{-2}+H^{-2}+D/H^4).
\end{equation}
\end{lem}

For instance, on $R^{1+u}\le D\le4R^2$ with
$H\ge R^{1+u-\eps}$, this gives $R^{-2-2u+4\eps+o(1)}$.
The term $H^{-1}D^{-1/2}$ in the estimate of
\cite[\S7]{Div} for weights of bounded variation could
be larger. The change here is to complete the sum before
opening the fourth power. Averaging the twist will then
amount to averaging a common translation in the dual sum.

\begin{proof}
With the normalised finite Fourier transform, the coefficient
at $a\bmod p$ of $k\mapsto L_p(xk)$ is
\begin{equation}\label{eq:localdual}
    p^{-1/2}\ind_{p\nmid a}\left(e_p(x/a)+\frac1{p-1}\right).
\end{equation}
Indeed, for $a\ne0$, summing over all $k$ first in the
Kloosterman term selects the variable $x/a$. Deleting $k=0$
adds $1/p$ inside the brackets and the centring adds
$1/(p(p-1))$. At $a=0$ the two terms cancel.
For $D$ write $c_x(a)$ for the Fourier coefficient.
It is the product of \eqref{eq:localdual} with $a$
replaced locally by $a/(D/p)\bmod p$.

Write $\theta=(y+z)/D$ with $y\in\{0,\ldots,D-1\}$
and $0\le z<1$. Fourier expansion and Poisson summation give
\begin{equation}\label{eq:dual}
 G_x((y+z)/D)=\sum_{r\in\Z}c_x(r-y)
                      \psi((r+z)H/D).
\end{equation}
Only $|r|\ll U$ contribute. In the fourth power keep $z$
fixed and average the product of four coefficients over
$x$ and $y$. Extract $D^{-2}$. The remaining average
factors over $p\mid D$.

For odd $p$ suppose that the two pairs of indices
$(r_1,r_2)$ and $(r_3,r_4)$ differ as multisets modulo $p$.
We claim that the local average is $O(1/p)$.
Each term with a factor $1/(p-1)$ has this bound.
The leading term averages a nontrivial additive character
over $x\ne0$, except when
\[
 \frac1{r_1-y}+\frac1{r_2-y}
               -\frac1{r_3-y}-\frac1{r_4-y}=0\pmod p .
\]
All poles are excluded from the local average.
The rational function is nonzero, since its simple
fractions have multiplicities of absolute value at most
two and some multiplicity is nonzero. There are $O(1)$
exceptional $y$, proving the claim. At the prime two
or for equal multisets we use a constant bound.

Equal integer multisets contribute $O(U^2)$ up to $R^{o(1)}$.
If $r_1\ne r_3,r_4$, all odd primes of multiset equality
divide $(r_1-r_3)(r_1-r_4)$. Thus the remaining average
for such a tuple is bounded by
\[
        R^{o(1)}(r_1-r_3,D)(r_1-r_4,D)/D .
\]
Fix $r_1,r_2$ and use
$\sum_{0<|b|\ll U}(b,D)\ll U\tau(D)$ for each difference,
by summing over divisors. This costs $R^{o(1)}U^4/D$
in total. If $r_1=r_3$ and $r_2\ne r_4$, use just
$(r_2-r_4,D)$ for a cost $R^{o(1)}U^3/D$.
The case $r_1=r_4$ follows by interchanging $r_3,r_4$.
The factors from $\psi$ are independent of $x,y$ and
uniformly bounded. Integrating in $z$ restores the desired
average and proves \eqref{eq:m4}.
\end{proof}

\subsect{Pointwise estimates}
We will use two standard forms of completion, including
a differencing step when a divisor is available. For this
use of the $q$-analogue of van der Corput's method on
Kloosterman sums see Irving \cite[Lemma~4.2]{Irv}.

\begin{lem}\label{lem:vdC}
For all $\theta$ and unit $x$,
\begin{align}
 |G_x(\theta)|&\ll R^{o(1)}\big(\sqrt D/H+D^{-1/2}\big),
                        \label{eq:point}\\
 |G_x(\theta)|^2&\ll R^{o(1)}
             \big(E/H+\sqrt B/H+B^{-1/2}\big)
  \qquad(D=EB,\ E\le H).        \label{eq:difference}
\end{align}
\end{lem}
\begin{proof}
The first estimate follows from \eqref{eq:dual} and
$|c_x(a)|\le R^{o(1)}D^{-1/2}$. For the second,
average the original sum over the changes of variable
$k\mapsto k+Ej$ for $1\le j\le J=\lfloor H/E\rfloor$.
The factor $L_E(xk)$ is independent of $j$ and bounded by
$R^{o(1)}$ by \eqref{eq:Weil}.
Restrict $|k|\le HR^\xi$ with any small fixed $\xi>0$.
The error is smaller than any fixed negative power of
$R$ by rapid decay. Cauchy--Schwarz in $k$ gives
\[
 |G_x(\theta)|^2\ll \frac{R^{\xi+o(1)}}{HJ^2}
   \sum_{|k|\le HR^\xi}\abs{\sum_{1\le j\le J}
       W((k+Ej)/H)L_B(x(k+Ej))e(Ej\theta)}^2+O(R^{-100}).
\]
The diagonal contributes $O(R^{\xi+o(1)}/J)$ by decay of
$W$. For $l=j'-j\ne0$, the additive phase in $k$ is gone.
The two weights and the cutoff together have uniformly
bounded variation. Complete the product with shift $El$
modulo $B$.

For clarity, at $p\mid B$ the unnormalised complete sums
to bound, up to a change of variable, are
\[
  \sum_{k\bmod p} L_p(xk)\ov{L_p(x(k+El))}e_p(ck).
\]
If $p\mid l$ the trivial bound is $O(p)$. Otherwise insert
\eqref{eq:localdual}. Terms containing a centring constant
contribute $O(1)$ in total, and the leading sum is
\[
  \sum_{a\bmod p,\ a(a+c)\ne0}
       e_p\left(\frac{x}a-\frac{x}{a+c}-(a+c)El\right).
\]
For $c=0$ only a nonconstant linear phase remains. For
$c\ne0$ the two distinct simple poles give the Weil bound
$O(\sqrt p)$ for rational functions \cite[Lemma~7]{DM}.
A simple pole rules out an expression $F^p-F+\text{constant}$.
Thus the complete sums modulo $B$ are
$\ll R^{o(1)}(l,B)^{1/2}\sqrt B$ by the Chinese remainder
theorem. The usual geometric sum bound for the interval
and partial summation give
\[
     \ll R^{\xi+o(1)}(l,B)^{1/2}
                  \big(\sqrt B+H/\sqrt B\big)
\]
for the sum in $k$. Finally
$\sum_{1\le l\le J}(l,B)^{1/2}\le J\tau(B)$.
Letting $\xi$ be arbitrarily small and using $J^{-1}\le2E/H$
proves \eqref{eq:difference}.
\end{proof}

\section{Crossing the two labels}\label{sec:crossing}

We now prove Proposition~\ref{prop:cross}. We use the crossing
of \cite[\S2]{Bal} and the cycle expansion of \cite[\S8]{Div}.
We can delete every block where two adjacent labels share
a prime, which will simplify the local components.

\subsect{A matrix on a common fibre}
Choose real smooth cutoffs $\chi,\psi$ supported on
$[1/2,3]$ and equal to one on $[1,2]$. Write
$b_i=b_{t_i}$. For a unit $w\bmod q$ form a real symmetric
matrix $B(w)$ with rows and columns indexed by $(i,n_i)$,
one group for each label $t_i$, where
\[
  n_i\in\cI_i(w)=\{n\in[N/2,3N]\cap\Z:n\equiv w/b_i\bmod q\}.
\]
Its entries are
\begin{equation}\label{eq:crossing}
 B_{i n_i,j n_j}(w)=\frac{\chi(n_i/N)\chi(n_j/N)}R
       \sum_{m\equiv b_i b_j/w\bmod q}
           \psi(m/M)^2 C_{t_j}(m,n_i)C_{t_i}(m,n_j).
\end{equation}
Indeed, after Cauchy--Schwarz in $m$ in \eqref{eq:S},
majorise by the weight $\psi^2$ before opening the square.
In a product of the term for $j$ and the conjugate term
for $i$, denote the first integer by $n_i$ and the second
by $n_j$. Then $mn_i\equiv b_j,\ mn_j\equiv b_i\bmod q$.
Setting $w=b_i b_j/m$ gives exactly \eqref{eq:crossing}.
In particular the possible $n_i$ depend only on $i,w$.
With $\alpha$ extended by zero and
$z_{i n_i}=c_{t_i}\ov{\alpha_{n_i}}$, the product of the
coefficients is $\ov{z_{i n_i}}z_{j n_j}$. Thus
\[
 S^2\ll MR\st_{w\bmod q} z(w)^*B(w)z(w),\qquad
                   \norm{z(w)}_2^2\ll RN/q .
\]
We need the mean of $\norm{B(w)}_{\op}$ with denominator $q$
to be $\gap R^{-2u}$.

On the units modulo $p$ the matrix of $C_{p,a}$ is a
permutation minus the projection onto constants. It has norm
at most one and is zero on the additional row and column
at the zero residue. The same norm bound holds for $C_t$
on residues modulo $t$ by tensor products. In an $n$ fibre
each residue modulo $t$ occurs $O(1+K_N/R)$ times, and in
an $m$ fibre $O(1+K_M/R)$ times. The operator repeating the
entries of a vector has norm at most the square root of the
largest repetition count. Thus one such kernel with a
cutoff on each variable has squared norm
\begin{equation}\label{eq:edge}
          \ll (1+K_N/R)(1+K_M/R)\ll R^{2\eps}.
\end{equation}
Each block in \eqref{eq:crossing} is $1/R$ times a product
of two such matrices. Its norm is $O(R^{-1+2\eps})$.

Set the blocks with $(t_i,t_j)>1$ to zero and call the
new matrix $B_0$. By \eqref{eq:qsize}, for each $i$ there
are $O(R^{1-6u-c})$ such labels $t_j$ for some fixed $c>0$.
This follows by summing $O(R/p)$ over $p\mid t_i$ and
decreasing the margin. The row sum bound on the symmetric
matrix of block norms gives
$\norm{B-B_0}_{\op}\gap R^{-2u}$ if $\eps$ is sufficiently
small. Since $\norm{B_0}_{\op}^8\le\tr B_0^8$, it remains
by H\"older's inequality to prove
\begin{equation}\label{eq:tracegoal}
             \frac1q\st_{w\bmod q}\tr B_0(w)^8\gap R^{-16u}.
\end{equation}

\subsect{Eight pairs of variables}
Use cyclic indices from 1 to 8. Each tuple of labels
$\mathbf t$ with $(t_i,t_{i+1})=1$ contributes $R^{-8}$
times
\begin{equation}\label{eq:cycle}
 Z(\mathbf t,w)=
 \sum_{\substack{n_i\equiv w/b_i,\ m_i\equiv b_i b_{i+1}/w\bmod q\\
                  1\le i\le8}}
   \prod_i \chi(n_i/N)^2\psi(m_i/M)^2
            C_{t_{i+1}}(m_i,n_i) C_{t_i}(m_i,n_{i+1}) .
\end{equation}
Taking the trace on the first fibre, with dimension
$O(R^{1+\eps})$, and applying \eqref{eq:edge} to each
pair of kernels gives $|Z|\ll R^{1+17\eps}$.
Put
\[
          D_*=\frac{t_1\cdots t_8}{\rad(t_1\cdots t_8)},\qquad
          \rad(d)=\prod_{p\mid d}p,\qquad
          f_i=(t_{i-1},t_{i+1}).
\]
Keep only tuples with
\begin{equation}\label{eq:repeats}
                       D_*\le R^{1+16u+20\eps}.
\end{equation}
For an omitted tuple the radical is at most
$2^8 R^{7-16u-20\eps}$. Each radical gives $R^{o(1)}$
tuples, since its primes can be assigned to subsets of
the eight squarefree labels. Thus the discarded total in
\eqref{eq:tracegoal} is $\ll R^{-16u-3\eps+o(1)}$.

\subsect{Poisson summation at every vertex}
Take periods $U_i=t_{i-1}t_{i+1}$ for $n_i$ and
$V_i=t_i t_{i+1}$ for $m_i$. In particular we keep the
product even if $f_i>1$. Let $\mathcal F(\mathbf h,\mathbf k)$
be the average over $z_i\bmod U_i$, $y_i\bmod V_i$ of
\[
   \prod_i C_{t_{i+1}}(y_i,z_i)C_{t_i}(y_i,z_{i+1})
                  e_{U_i}(h_i z_i/q)e_{V_i}(k_i y_i/q).
\]
Poisson summation gives
\begin{equation}\label{eq:poisson}
 Z=(K_NK_M)^8
     \sum_{\mathbf h,\mathbf k}\mathcal F(\mathbf h,\mathbf k)
        e_q(Aw+B/w)
     \prod_i\wh{\chi^2}(h_iK_N/U_i)\wh{\psi^2}(k_iK_M/V_i),
\end{equation}
where the residues $A,B$ are
\begin{equation}\label{eq:AB}
          A=\sum_i\frac{h_i}{b_i U_i},\qquad
          B=\sum_i\frac{k_i b_i b_{i+1}}{V_i}\pmod q .
\end{equation}
The same letter $B$ also used for the matrix will only
denote this residue in the rest of the trace calculation.
We truncate all $h_i,k_i$ to absolute values at most
$H_N,H_M$, respectively, where
\begin{equation}\label{eq:H}
 H_N=\frac{R^{2+2\eps}}{K_N},\qquad
 H_M=\frac{R^{2+2\eps}}{K_M},\qquad
 \begin{cases}
 R\le H_N\le R^{1+u+3\eps},\\
 R\le H_M\le R^{1+2u+3\eps}.
 \end{cases}
\end{equation}
By rapid decay the error is smaller than any fixed negative
power of $R$.

\subsect{Isolated edges and paths of length two}
View $n_i,m_i$ as vertices in the cycle \eqref{eq:cycle}
and each kernel as an edge labelled by its modulus.
For each prime $p$ retain only edges with $p$ in their
labels. No $m_i$ has degree two since adjacent labels
are coprime. A vertex $n_i$ has degree two precisely when
$p\mid f_i$. At that vertex the period contains $p^2$,
and summing over the lifts from $p$ forces $p\mid h_i$.
In particular
\begin{equation}\label{eq:f}
                        f_i\mid h_i\quad(1\le i\le8).
\end{equation}
Every nonempty component is now a single edge or a path
with two edges meeting at an $n_i$. Components use
disjoint residue variables at this prime.

A single edge gives, with fixed units $\lambda,\mu$
from the Chinese remainder theorem,
\[
   p^{-2}\sum_{x,y\bmod p}C_{p,a}(x,y)
        e_p(\lambda h x+\mu k y)
                   =p^{-3/2}L_p(a\lambda\mu hk).
\]
For unit frequencies this follows by substituting $y=a/x$
in the indicator. At a zero frequency both terms cancel.
Extract $p^{-3/2}$ per edge also on a two-edge path.
The mean absolute product of its kernels is $\le4/p^2$
by summing at the leaves, since
$\sum_y |C_{p,a}(x,y)|\le2$. Thus the remaining cost is
$\le4p$. Retain the phases in the $k_i$ at the leaves.
Multiplying over all paths gives a factor
\begin{equation}\label{eq:paths}
     \sum_\nu c_\nu\prod_j e(\theta_{\nu j}k_j),
                 \qquad\sum_\nu |c_\nu|\ll R^{o(1)}\prod_i f_i .
\end{equation}
Both $c_\nu$ and the twists may depend on the tuple and
on $\mathbf h$, and are independent of $w,\mathbf k$.

At $m_j$ the two isolated parts have coprime moduli
\begin{equation}\label{eq:D}
       d_{j,1}=t_{j+1}/f_j,\qquad d_{j,2}=t_j/f_{j+1},
              \qquad D_j=d_{j,1}d_{j,2}.
\end{equation}
They give $L_{D_j}(x_j k_j)$ where
\begin{equation}\label{eq:x}
 x_j\equiv\lambda_j h_j\bmod d_{j,1},\qquad
 x_j\equiv\mu_j h_{j+1}\bmod d_{j,2}
\end{equation}
for fixed units depending only on the tuple, the classes
and $q$. A nonunit $x_j$ gives zero. Since each label
occurs on two edges, the scale left in \eqref{eq:poisson}
after the extraction is
\begin{equation}\label{eq:scale}
      (K_NK_M)^8\prod_i t_i^{-3}
                  \ll R^{8+32\eps}(H_N H_M)^{-8}.
\end{equation}
The exterior $R^{-8}$ from the eight blocks remains
the normalisation for the sum over tuples.
Thus we have to overcome a factor just above $R^8$ using
the averages over the labels, the frequencies and $w$.

\section{Counting frequencies at intermediate conductors}\label{sec:conductors}

For a divisor $q'$ of $q$, let $y=\log_R q'$ and
$b_0=2+u+4\eps$. We first impose $A=0\bmod q'$,
leaving at least two adjacent $h_i$ free.
The determinant argument of \cite[\S4]{Bal} and
\cite[Lemma~9.1]{Div} gives a saving of one power of $R$
per index for which we can lift a congruence to an equality.
We also count the possible multiples of $q'$ when the
last equality need not lift.

\begin{lem}\label{lem:det}
For $0\le m\le6$ let $\cM_m(\mathbf t)$ be the largest
multiplicity of any residue modulo $q'$ as a value of
\[
        \sum_{i=2}^{m+1}\frac{h_i}{b_i t_{i-1}t_{i+1}},
                  \qquad |h_i|\le H_N,\qquad f_i\mid h_i .
\]
An empty sum has maximum multiplicity one.
For $y\ge m b_0$,
\begin{equation}\label{eq:det}
 R^{-8}\sum_{\mathbf t}\cM_m(\mathbf t)
    \prod_{i=2}^{m+1}f_i \ll R^{o(1)}(H_N/R)^m .
\end{equation}
For $m<6$ and still $y\ge m b_0$, the same estimate with
$m+1$ in place of $m$ holds at extra cost
\begin{equation}\label{eq:partial}
                      1+R^{(m+1)b_0-y}.
\end{equation}
We may sum over all label tuples. Both estimates hold for
any rotation of the positions.
\end{lem}

\begin{proof}
Fix $t_1,t_2$ and reveal the next labels in order.
At step $i$ we introduce $h_i$ and $t=t_{i+1}$.
Its coefficient is $C/t$ with $C=1/(b_i t_{i-1})$
already determined and invertible modulo $q'$.
Consider differences of representations of one target.
After division by $C$ they give
\begin{equation}\label{eq:fresh}
 h/t\equiv\sum_{j=1}^{i-2}a_j u_j\bmod q',\qquad
 |h|,|a_j|\le2H_N,\qquad f=(t,t_{i-1})\mid h .
\end{equation}
Here $h$ is the difference of the two new numerators,
the $a_j$ are signed differences of the preceding ones,
and all $u_j$ are independent of $t$.

Consider the solutions of \eqref{eq:fresh} for all choices
of the new label. Choose a maximal linearly independent
family over $\Q$ of the integer vectors $(a_j)$ in these
solutions. Write $r\le i-2$ for the rank, $h_\nu^*/t_\nu^*$
for the corresponding fractions and $D$ for a nonzero
minor of order $r$, with empty minor one.
By Cramer's rule any other vector, multiplied by $D$,
is an integer linear combination of these vectors with
coefficients $D_\nu$ bounded, like $D$, by $r!(2H_N)^r$.
Hence
\[
  \underbrace{D\prod_\nu t_\nu^*}_{E} h
       -t\sum_\nu D_\nu h_\nu^*
                     \prod_{\lambda\ne\nu}t_\lambda^*
                  =l q',\qquad l\in\Z .
\]
In particular when $r=0$ this reads $h=lq'$.
No division by $D$ modulo $q'$ has been used.
The integer $E$ is nonzero, of size $R^{O(1)}$ and fixed
before the new $t$ is chosen. The left side has size
$O((H_NR)^{r+1})$. When $r+1\le m$ we have $l=0$ for
large $R$ by \eqref{eq:H} and $y\ge mb_0$. At an
additional step $r+1\le m+1$ there are at most a constant
times \eqref{eq:partial} possible values of $l$.

For any target with a representation, fix one reference
representation. For fixed $l$ we have $Eh\equiv lq'\bmod t$.
Since $f\mid h$, this requires $f\mid lq'$ and restricts
$h/f$ to a single residue modulo $(t/f)/(t/f,E)$ if
soluble. With $H_N\ge R$ this gives
$O((H_N/R)(t/f,E))$ possibilities for the new numerator.
Each leaves at most the preceding maximum multiplicity.
To pay the new factor $f$ in the sum use
\[
 \sum_{t\sim R} f(t/f,E)
  \le \sum_{d\mid t_{i-1}}d\sum_{a\le2R/d}(a,E)
                   \ll R\tau(t_{i-1})\tau(|E|)=R^{1+o(1)}.
\]
Thus the mean growth per step is at most
$R^{o(1)}H_N/R$, with the cost \eqref{eq:partial}
at most once. Trivial summation of the unused labels
completes the proof.
\end{proof}

\subsect{The conductor split}
Let $d_A=q/(q,A)$. We first bound the part of
\eqref{eq:tracegoal} with $d_A>R^4$.
Set
\[
   d=q/(q,A,B),\quad q'=q/d,\quad \lambda=\log_R d>4,
         \qquad y=\log_R q'.
\]
For fixed tuple and frequencies, the average over $w$
costs $R^{-\lambda/2+o(1)}$ by \eqref{eq:Weil}.
At fixed $d$ retain only the congruences $A=B=0\bmod q'$
after taking absolute values. The number of choices of $d$
is $R^{o(1)}$. If $q'=1$ both congruences are vacuous
and we use just the Weil estimate.

Before imposing the congruences, the contribution is bounded
by $R^{8+32\eps-\lambda/2+o(1)}$ by \eqref{eq:scale},
\eqref{eq:paths} and the pointwise bound
$|L_{D_j}|\le R^{o(1)}$. Indeed $f_i\le2H_N$ so that
the number $O(H_N/f_i)$ of multiples in \eqref{eq:f}
pays the factor $f_i$. The congruence for $B$ fixes $k_1$
modulo $q'$ for given $k_2,\ldots,k_8$, saving
$R^{\min(y,1)}$ up to constants. These variables are
independent of the count for $A$.

For $A$, choose $m=\min(6,\lfloor y/b_0\rfloor)$.
Use Lemma~\ref{lem:det} and count all other $h_i$ with
their divisibilities as before. The target for the $m$
numerators may depend on all the labels, which is why we
took the maximum in the lemma. The saving is $R^{s(y)-o(1)}$,
where
\[
 s(y)=\begin{cases}
     m+\max(0,1-(m+1)b_0+y),&m<6,\\
     6,&m=6 .
    \end{cases}
\]
Indeed for $m<6$ we take the better of \eqref{eq:det}
and the estimate for one further index.

We check that
\begin{equation}\label{eq:middle}
        8-\lambda/2-\min(1,y)-s(y)<-16u
\end{equation}
with a fixed gap for small $\eps$. For $m=6$ the left
side is less than $-1$. For $y\le1$ it is at most
$8-(\log_R q)/2$, which suffices by \eqref{eq:qsize}.
For $m<6$ and $y\ge1$ the maximum of $y/2-s(y)$ on
$mb_0\le y<(m+1)b_0$ occurs at the change of slope.
It equals
\[
        1/2+(m+1)(u+4\eps)/2\le1/2+3(u+4\eps)<1 .
\]
Since $\lambda+y=\log_R q$, this proves \eqref{eq:middle}.
Take $\eps$ small enough to absorb $32\eps$ into the gaps.
This proves the required bound on the part with $d_A>R^4$.
For $d_A\le R^4$ only the $h_i$ are restricted, a feature
we will need to use Lemma~\ref{lem:four}.

\section{Four positions for the fourth moment}\label{sec:four}

Assume $d_A\le R^4$. For each of the $R^{o(1)}$ possible
$d_A$ use $q'=q/d_A$ so that
\[
  A=0\bmod q',\qquad \log_R q'\ge\log_R q-4
                        >12+32u\ge 6(2+u).
\]
There is a fixed margin in the strict inequality.
We may therefore use Lemma~\ref{lem:det} with $m=6$
for sufficiently small $\eps$. We will need an additional
saving beyond these six powers of $R$. Throughout this
argument the margin in $u<1/18$ and the margins in
\eqref{eq:qsize} and \eqref{eq:E} are given first.
We choose the auxiliary $\xi$ of Lemma~\ref{lem:pick}
small in terms of them. We can then take $\eps$ as
small as necessary, including in Section~\ref{sec:conductors}.

\subsect{Eight short sums}
Fix $\mathbf t,\mathbf h$ and a term of \eqref{eq:paths}.
Drop $e_q(Aw)$ upon taking the absolute value \emph{after}
summing the $k_i$. The normalised sum in $k_j$ is
\begin{equation}\label{eq:G}
 G_j(w)=\frac1{H_M}\sum_{|k|\le H_M}
        \wh{\psi^2}(k/H_j)L_{D_j}(x_j k)
         e(\theta_{\nu j}k)e_q(c_j k/w).
\end{equation}
Here $H_j=V_j/K_M$ and $c_j=b_j b_{j+1}/V_j\bmod q$
is a unit. We may suppose all $x_j$ are units,
by the zero convention. Since
\[
         H_j\ge R^{1+u-\eps},\qquad
          H_j/H_M\le4R^{-2\eps},
\]
we can apply Section~\ref{sec:dual} with $W=\wh{\psi^2}$.
For pointwise estimates we may restore the tails at
negligible cost. We retain the truncation when passing
from a grid to an integral.

\begin{lem}\label{lem:pick}
For each tuple satisfying \eqref{eq:repeats} there is
a set $\mathcal J$ of four indices such that $D_j\ge R^{1+u}$
for $j\in\mathcal J$ and
\begin{equation}\label{eq:fourpoint}
                   \prod_{j\notin\mathcal J}|G_j(w)|\gap R^{-14u}.
\end{equation}
The margin can be chosen independently of sufficiently small
$\eps$.
\end{lem}
\begin{proof}
A prime in $r$ labels occurs in the $f_i$ once for each
pair at distance two among its positions. These pairs
are edges in two disjoint cycles of length four.
A full cycle contributes four edges for three repetitions,
and a nonempty proper subset of a cycle induces at most
its size minus one edges. It follows that
\begin{equation}\label{eq:graph}
            \prod_i f_i\le D_*^{4/3},\qquad
            f_i f_j f_k\mid D_* \quad(i,j,k\ \text{distinct}).
\end{equation}
For the latter bound, any three edges form a forest.

If five $D_j$ were below $R^{1+u}$, the corresponding
five edges $(j,j+1)$ in the original eight-cycle would
contain three disjoint edges. Indeed they form paths and
one can take alternate edges of each path, starting with
the first. By \eqref{eq:D} this would give
\[
 R^{3(1-u)}<\prod_i f_i
   \le R^{(4/3)(1+16u+20\eps)},
\]
which is impossible for $u\le1/18$ and small $\eps$.
Thus at least four positions satisfy $D_j\ge R^{1+u}$.

Fix a small $\xi>0$, then take $\eps$ sufficiently small
in terms of $\xi$ and the margins. Write $z=7u+\xi$.
Every position with $D_j\ge R^z$ gives
\begin{equation}\label{eq:onepoint}
                         |G_j(w)|\gap R^{-7u/2}.
\end{equation}
Indeed, if at least one prime is lost from $t_jt_{j+1}$
in \eqref{eq:D}, then $D_j\gap R^{2-6u}$ by
\eqref{eq:qsize}. Both terms in \eqref{eq:point} suffice
since $H_j\ge R^{1+u-\eps}$. Otherwise take $E\mid t_j$
from \eqref{eq:E} and $B=D_j/E$ in \eqref{eq:difference}.
Then $E/H_j\gap R^{-7u}$ and
$\sqrt B/H_j\gap R^{-7u}$ by the upper and lower bounds
on $E$, respectively. Finally $B\ge R^{1+6u}$ and
$1/2+3u>7u$ with a fixed gap. This proves \eqref{eq:onepoint}.
If it applies everywhere, any four eligible positions
give the assertion.

Suppose now that $D_j<R^z$. Then $f_j f_{j+1}>R^{2-z}$.
By \eqref{eq:graph}, for $k\ne j,j+1$ we have
\[
       f_k<R^{-1+23u+\xi+20\eps}<R^{6u}
\]
by $17u<1$ with a margin. Hence these six $f_k$ are one
by \eqref{eq:qsize}. As $f_j,f_{j+1}\le2R$, each is
larger than $R^{1-z}/2$. Consequently
\[
                  R\le D_{j-1},D_{j+1}\ll R^{1+z}.
\]
For example $D_{j-1}=t_{j-1}t_j/f_j$ with $f_j\mid t_j$.
The five other positions have $D_i=t_it_{i+1}$. Choose
four of these for $\mathcal J$. Bound $G_j$ trivially by
$R^{o(1)}$ and use \eqref{eq:point} on both neighbours.
Each of them saves an exponent at least
$1/2-5u/2-\xi/2-\eps$ up to $o(1)$. The last position
gives \eqref{eq:onepoint}, so the total saving is at least
\[
                  1-3u/2-\xi-2\eps+o(1)>14u
\]
with a margin. This proves \eqref{eq:fourpoint}.
\end{proof}

\subsect{Averaging a translated grid}
For the four positions in $\mathcal J$ use
\[
              \prod_{j\in\mathcal J}|G_j(w)|
                  \le\frac14\sum_{j\in\mathcal J}|G_j(w)|^4 .
\]
Fix a summand $j$. In the average with denominator $q$
enlarge the units $c_j/w$ to all residues modulo $q$ by
positivity. The fourth power of the absolute value
of the trigonometric polynomial in \eqref{eq:G} has
frequencies of absolute value $\le4H_M<q$.
Its mean on the translated grid is exactly its integral
on $\T$. This removes $\theta_{\nu j}$, even though it
may depend on every $h_i$. We can now use the sum of
absolute coefficients in \eqref{eq:paths}.

Write $W_j(x)$ for the integral just obtained with $x$
in place of $x_j$. It depends only on the tuple, the
multiplier and the fixed scales and weight. By restoring
the tails in the integral and applying Lemma~\ref{lem:four},
\begin{equation}\label{eq:good}
 \frac1{\varphi(D_j)}\st_{x\bmod D_j} W_j(x)
              \ll R^{-2-2u+4\eps+o(1)}\qquad(D_j\ge R^{1+u}).
\end{equation}
Indeed $D_j\le4R^2$, $H_j\ge R^{1+u-\eps}$ and the
normalisation contributes a factor $(H_j/H_M)^4\ll1$.
In particular, extending the tails in this step is done
after the grid average. It needs no uniform quadrature
statement for infinite Fourier series.

\subsect{Keeping two numerators free}
For the term indexed by $j$ leave $h_j,h_{j+1}$ free
in the congruence for $A$. The six remaining positions
are consecutive and Lemma~\ref{lem:det} is available.
By \eqref{eq:x}, the free pair gives
\begin{equation}\label{eq:free}
 \frac{f_j f_{j+1}}{H_N^2}
 \sum_{\substack{|h_j|,|h_{j+1}|\le H_N\\
                 f_j\mid h_j,\ f_{j+1}\mid h_{j+1}\\
                 (x_j,D_j)=1}}
        W_j(x_j)
       \ll\frac1{D_j}\st_{x\bmod D_j} W_j(x).
\end{equation}
Indeed $f_j d_{j,1}=t_{j+1}$ is squarefree, so
$(f_j,d_{j,1})=1$. Fixing the first component of $x_j$
therefore restricts $h_j$ to one class modulo $t_{j+1}$.
Similarly $h_{j+1}$ is restricted modulo $t_j$.
Since $H_N\ge R$, the multiplicity is
$O(H_N^2/(t_jt_{j+1}))$ as required.

The other six numerators contribute at most their maximum
multiplicity times the corresponding six factors $f_i$.
After \eqref{eq:free} and \eqref{eq:good} the bound is
uniform in the tuple, so Lemma~\ref{lem:det} gives a saving
$R^{6-o(1)}$ in the normalised sum. We may sum over all eight
possible choices of $j$, using \eqref{eq:good} only when
$D_j\ge R^{1+u}$. Combining this with \eqref{eq:scale}
and \eqref{eq:fourpoint}, for some fixed $c>0$ the total is
\[
  \ll R^{8+32\eps+o(1)}
            R^{-14u-c}R^{-2-2u+4\eps}R^{-6}
                   \gap R^{-16u}.
\]
This holds on taking $\eps$ sufficiently small. Together
with Section~\ref{sec:conductors} it proves
\eqref{eq:tracegoal} and Proposition~\ref{prop:cross}.

\section{Returning to primes}\label{sec:primes}

We prove Theorem~\ref{th:family}. Write $\cL=\log X$.
For a specified reduced class and its projections put
\[
 I_v(n)=\ind_{n\equiv a\bmod v},\qquad
 J_v(n)=\frac{\ind_{(n,v)=1}}{\varphi(v)},\qquad
 \Delta_v=I_v-J_v.
\]
For a finitely supported sequence $g$ write
$\cE(g;v)=\max_{(a,v)=1}\abs{\sum_n g(n)\Delta_v(n)}$.
All fixed logarithmic losses will be absorbed by first
asking for larger savings. Each modulus in the family
is assigned just one factorisation as in Theorem~\ref{th:family}.

\subsect{Products and endpoints}
Start with $\Lambda$. The classical Bombieri--Vinogradov
theorem handles $\ell\le\sqrt X\,\cL^{-B_1}$ with $B_1$
sufficiently large. The change from $\sum_{n\le y}\Lambda(n)/\varphi(\ell)$
to the mean with $J_\ell$ costs at most
$O(\cL\tau(\ell)/\varphi(\ell))$ per modulus, by summing
prime powers at the primes dividing $\ell$.
For the remaining moduli move $y$ to a grid of spacing
$X\cL^{-B_2}$ and remove the initial segment up to this
spacing. The total cost is
\[
 \ll\cL\sum_{\ell\le Y}
             \left(\frac{X\cL^{-B_2}}{\varphi(\ell)}+1\right)
                    \ll X\cL^{2-B_2}+Y\cL.
\]
Take $B_2>A+5$ and sum over grid points.

Use the product reduction of \cite[\S7]{Bal} as in
\cite[\S11]{Div}. We specify the inputs and the ranges
needed here. Heath-Brown's identity \cite{HB} on $n\le X$ is
\[
 \Lambda=\sum_{j=1}^6(-1)^{j-1}\binom6j
            \mu_{\le X^{1/6}}^{*j}*1^{*(j-1)}*\log ,
\]
where $*$ denotes Dirichlet convolution, $1$ the constant
sequence and $\mu_{\le Z}(n)=\mu(n)\ind_{n\le Z}$.
Take the smooth partitions of \cite[(7.1)--(7.2)]{Bal}
of relative width $O(\cL^{-B_3})$, retaining the sharp
upper limits on the M\"obius variables. Divide the
logarithmic weight by $\cL$. Each free variable has a weight
in scale coordinates supported on $[1,2]$ with derivative
bounds $\norm{\psi^{(j)}}_\infty\ll((j+1)\cL)^{Cj}$
for some fixed $C$. These bounds follow by taking differences
of dilations of a smooth cutoff of Gevrey order two.

Discard the boxes meeting a boundary on the product.
Their combined absolute weight per integer is
$O(\cL\tau(n)^{12})$ on intervals of relative width
$O(\cL^{-B_3})$. By \cite[Lemma~10.9]{May} with shift zero,
their cost summed over $\ell\le X^{0.51}$ is
$O(X\cL^{C'-B_3})$ per endpoint, for $C'$ independent of
$B_3$. Indeed the containing intervals may have lengths
at least $X^{0.99}$, and
$\sum_{\ell\le Y}\tau(\ell)^C/\ell\ll\cL^{O_C(1)}$.
Take $B_3$ sufficiently large in terms of $A,B_2$.

There are only $\cL^{O(1)}$ remaining boxes.
Let $x$ be the product of the scales of one box, so that
$X\cL^{-O(1)}\le x\ll X$. As in \cite[\S7]{Bal}, factors
supported only at one are absorbed as scalars with scale one.
We take starting points for which each nonconstant group
of combined scale $N$ lies in $n\sim N$. All scale
exponents are nonnegative. The coefficients of every
group are bounded by a fixed power of $\tau$ up to constants.
Use $a_n,b_m$ for the two sequences in a grouping, reserving
$\alpha$ and $\beta$ for exponents.
When $N\ge x^{0.4}$ we use the Siegel--Walfisz condition
\begin{equation}\label{eq:SW}
 \abs{\sum_{\substack{n\sim N\\(n,h)=1}}a_n\Delta_v(n)}
     \ll_D \tau(h)^{C_1}N\cL^{-D}
     \qquad(h,v\ge1,\ (a,v)=1)
\end{equation}
for every $D>0$, with $C_1$ fixed. This is
\cite[(7.3)]{Bal}. In each group one variable has scale
at least $x^{0.03}$, since there are at most twelve.
The estimate follows by fixing all the others, using
Siegel--Walfisz for $\mu$ or elementary counting for a free
variable, with the auxiliary coprimality included.

For $NM=x$, $x^{0.4}\le N,M\le x^{0.6}$ and two such
groups put $g_h(n)=(a*b)(n)\ind_{(n,h)=1}$.
For every fixed $\sigma>0$ the convolution estimate
\cite[(7.4)]{Bal} gives
\begin{equation}\label{eq:below}
       \sum_{v\le x^{1/2-\sigma}}\cE(g_h;v)
               \ll_{D,\sigma} \tau(h)^{C_2} x\cL^{-D}
\end{equation}
with $C_2$ fixed independently of $D$. To recall the
uniformity in $h$, write each modulus as $er$ with $r>1$
the conductor of a nonprincipal character in the
discrepancy. The two sequences then carry coprimality
to $eh$. For small $r$ use \eqref{eq:SW} with this
auxiliary integer. For $r\sim T$ above a sufficiently
large power of $\cL$, the multiplicative large sieve
\cite[Chapter~7]{IK} and Cauchy--Schwarz give, for each
$e$ and before the factor $1/\varphi(e)$,
\[
   \ll\cL^{O(1)}\left(T\sqrt x+x/T+\sqrt{xN}+\sqrt{xM}\right).
\]
Here the character expansion costs at most
$1/(\varphi(e)\varphi(r))$ per character. This proves
\eqref{eq:below} after summing over $e$ and $T$.

\subsect{The unbalanced estimate used in the proof}
For modulus factors $q\sim Q,r\sim R$ put
$QR=x^{1/2+\delta'}$, $\delta_+=\max(\delta',0)$.
We divide the selected factors and their products or
complements into dyadic intervals as needed. Hence
$-o(1)\le\delta'\le\delta+o(1)$ and
$QR\ge\sqrt x\,(\log x)^{-C}$ for fixed $C$.
The exponents in base $x$ of dyadic representatives
differ by $o(1)$ from those in base $X$ of the factors.

We use \cite[Proposition~2.1 and (2.4)--(2.5)]{Div}
in the following form. Suppose $N=x^{1/2-\beta}$,
$M=x^{1/2+\beta}$ with $0\le\beta\le0.1$ and the
coefficients as above. Write $\rho=\log_x R\le0.14$.
Require a divisor $G$ of $q$ of exponent $g$ and divisors
$L_1,L_2,L_3$ of $r$ of exponents $e_1,e_2,e_3$.
They may equal one or repeat. With fixed gaps in
\begin{equation}\label{eq:away}
 \begin{split}
    g+e_1+e_2+e_3+3\delta_+ &<\beta<\rho-3\delta_+,\\
             5(\rho-1/10+3\delta_+)&<g+2e_1+e_2+e_3 ,
 \end{split}
\end{equation}
the sum of $\cE(a*b;qr)$ over these pairs is
$\ll_D x\cL^{-D}$ for all $D>0$. Indeed $R$ is smaller than $Q$ by a power, and the two
parameters $Z,K$ of that proposition satisfy
$Z=x^{2\delta_+}$ and $K=x^{\rho-\beta-\delta'}$.
Substitution gives \eqref{eq:away}, allowing $o(1)$
changes since $\delta_+-\delta'=o(1)$.
Only the bilinear proposition is used here. Its level
assumption $QR\le x^{0.51}$ holds throughout.
\subsect{Three overlapping intervals}
Suppose some subproduct of the scales has exponent
in $[0.4,0.6]$. Group the variables accordingly, using
$x^{1/2-\beta}$ for the shorter scale.
Take a sufficiently small fixed $\sigma>0$ depending
on $\delta,\eta$. We choose it after the margins in
the local estimates and after their small parameters.
For $3\delta_++\sigma\le\beta\le0.1$ apply
\eqref{eq:away} with the following choices, in which
$q=\ell/r$.
\begin{equation}\label{eq:choices}
\begin{array}{c|c|c|c|c}
 r&G&L_1=L_2=L_3&\text{lower endpoint for }\beta&
                        \text{upper endpoint for }\beta\\ \hline
 d&1&1&3\delta_+&w-3\delta_+\\
 dP&p&P&\alpha+3\gamma+3\delta_+&w+\gamma-3\delta_+\\
 dpP&1&pP&3v+3\delta_+&w+v-3\delta_+
\end{array}
\end{equation}
All exponents in the table are accurate up to $o(1)$.
For the cuts one may take $\delta_+$ from a single
dyadic interval for $\ell$, since changing the factorisation
affects it by $o(1)$.

Figure~\ref{fig:choices} illustrates why the last row can
be useful. We check the overlaps at the upper level $\delta$.
By \eqref{eq:pair},
\begin{equation}\label{eq:86}
    4v-10\delta\le86/878<1/10,\qquad
    7v/2+2\delta\le86/878<1/10 .
\end{equation}
Indeed, substituting $\min(24\delta,(1/2-31\delta)/17)$
for $v$ gives functions maximal at $\delta=1/878$.
Since $\gamma<v-6\delta$ and $\alpha<\gamma$,
\eqref{eq:third} and \eqref{eq:86} give
\[
           w>\alpha+3\gamma+6\delta,\qquad
           w+\gamma>3v+6\delta
\]
with fixed gaps. Thus the intervals overlap.
The largest $\rho$ is $w+v<0.13$, and the last upper
endpoint exceeds $0.1$ with a margin.

It remains to check the second line of \eqref{eq:away}.
For the first two rows this follows from the upper
bound in \eqref{eq:third}, since $\alpha<\gamma$.
For the last row we would need $w<1/10-3\delta-v/5$
with a margin. If $w\le1/10-3\delta-v/5-\delta/10$,
this holds. Otherwise the second upper endpoint is
at least
\[
       1/10+\gamma-6\delta-v/5-\delta/10-o(1)>1/10
\]
with a margin by $\gamma>12\delta$ and $v\le24\delta$.
In this case use only the first two rows.
The fixed gaps allow us to shrink all the open intervals
by a small fixed amount while preserving the cover
from $3\delta_++\sigma$ to $0.1$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=0.105cm,y=0.56cm,
 bar/.style={line width=2.7pt,ink},every node/.style={font=\small}]
 \draw[->] (0,0)--(111,0) node[right] {$10^3\beta$};
 \foreach \x in {0,20,40,60,80,100}
  \draw (\x,0.12)--(\x,-0.12) node[below] {$\x$};
 \draw[thin,dashed] (4.2,0)--(4.2,3.8) (100,0)--(100,3.8);
 \foreach \y/\l/\r/\t in {3/4.2/79.8/d,2/65.3/97.2/dP,1/83.1/106.1/dpP}{
  \node[left] at (-1,\y) {$\t$};
  \draw[bar] (\l,\y)--(\r,\y);
  \filldraw[fill=white,draw=ink,thick] (\l,\y) circle [radius=2.2pt]
                                  (\r,\y) circle [radius=2.2pt];}
\end{tikzpicture}
\caption{The open intervals in \eqref{eq:choices} for
$10^3(\delta,\alpha,\gamma,w)=(1.4,8.9,17.4,84)$ at the
upper level. In units of $10^{-3}$ the second row ends at
$97.2$ and the third extends from $83.1$ to $106.1$.
To the left of the first row the next two estimates cover
the interval from $0$ to just beyond $4.2$.}
\label{fig:choices}
\end{figure}

\subsect{Varying $p$ and then $pP$}
There remain the ranges
\begin{equation}\label{eq:central}
 \begin{array}{c|c}
   \delta_++\sigma\le\beta\le3\delta_++\sigma & t=p\\
                0\le\beta\le\delta_++\sigma & t=pP .
 \end{array}
\end{equation}
Discard the moduli with $p'^2\mid\ell$ for some prime
$p'\mid pP$. On each dyadic interval of moduli their
proportion is $\ll\sum_{n>X^{6\delta}}n^{-2}\ll X^{-6\delta}$.
The trivial bound $x^{o(1)}(x/\ell+1)$ for the grouped
discrepancy gives a power saving in total.
Hence $t$ in \eqref{eq:central} is squarefree and
$q=\ell/t$ is coprime to it. On a dyadic range
$q\sim Q,t\sim R$ we have $\delta'=\log_x(QR)-1/2$
and use $\delta_+=\max(\delta',0)$ up to $o(1)$
in the cutoffs. The exact identity at the product $mn$ is
\begin{equation}\label{eq:peel}
 I_q C_t=\Delta_{qt}+
          \sum_{\substack{h\mid t\\h>1}}\mu(h)J_h\Delta_{qt/h}.
\end{equation}
In fact the subtracted means cancel by $\sum_{h\mid t}\mu(h)=0$.
For $h>1$ we have $qt/h\le x^{1/2-\sigma}$ for small
enough $\sigma$. Fix $h$ and apply \eqref{eq:below}
with the coprimality from $J_h$. Given $h$ and $qt/h$
the original modulus is determined. Summing the cost
with $\sum_{h\le X}\tau(h)^{C_2}/\varphi(h)\ll\cL^{O(1)}$
suffices for these terms.

For $I_q C_t$, fix $q$ and choose both residue classes
and a unit complex phase independently at each $t$.
The sequences are the same for all these labels. Their
divisor bounds cost $x^{o(1)}$ in the two propositions.
In the first row of \eqref{eq:central}, with
$N=x^{1/2-\beta}, M=x^{1/2+\beta}$, we have
$\log_x R=\alpha+o(1)$. The conditions of
Proposition~\ref{prop:tree} hold since
\[
   \beta>\delta',\qquad \beta+\delta'<\alpha,\qquad
       6\delta'<\alpha,\qquad 24\alpha<1/2+\delta'
\]
with fixed gaps, using $6\delta<\alpha<v/2<1/68$.
In particular $H_0=x^{\alpha+\delta'-\beta+o(1)}>1$.
Summing the result over $q\sim Q$ saves a fixed power on $x$.

For the second row, put $r_0=\log_x R=v+o(1)$,
$u=\delta_+/r_0$ and use $N=x^{1/2+\beta},M=x^{1/2-\beta}$.
We have $u<1/18$ with a margin, and
\[
 \log_x q-(16+32u)r_0
         =1/2-17v-31\delta_++o(1)
\]
is bounded below by a positive constant.
The prime conditions and \eqref{eq:E} with $E=P$
follow from \eqref{eq:pair} and the hypothesis on the
prime factors of $P$.
The exponents in base $R$ of $K_N,K_M$ are
$1-u+\beta/r_0+o(1)$ and $1-u-\beta/r_0+o(1)$.
As $r_0$ is bounded away from zero, we can choose $\sigma$
so small that \eqref{eq:orient} holds.
Proposition~\ref{prop:cross} summed over $q$ saves a
fixed power on $Q\sqrt{x}R^{1-u}\le x$.
This completes the proof for all boxes with a subproduct
in the indicated interval.
\subsect{Three smooth variables}
For completeness, suppose there is no subproduct with
exponent in $[0.4,0.6]$. If some exponent exceeds $0.6$,
the variable is free of a M\"obius weight. Holding all other
variables fixed, elementary counting in a residue class
and partial summation give a discrepancy $\ll\cL^{O(1)}$.
Indeed a nonunit product of the other variables gives
zero, and counting the units in the main term has error
$O(\tau(\ell)/\varphi(\ell))=O(1)$ after division.
Thus the cost is at most $x^{0.4+o(1)}$ per modulus.

Otherwise all exponents are below $0.4$. Let $m$ be
the sum of those at most $0.2$. Adding these one at a time
from zero cannot cross $[0.4,0.6]$, so $m<0.4$. Starting
instead at each remaining exponent $z_i$ gives $m+z_i<0.4$.
Every two remaining exponents sum to more than $0.6$,
and there must be exactly three. Indeed four would have
sum greater than one, and two or fewer could not reach
one even with $m$. Summing the three bounds $m+z_i<0.4$
gives $m<0.1$.

Each of the three variables is free since its scale
exceeds $x^{0.2}>X^{1/6}$. Apply \cite[Proposition~5.4]{May}
with these three smooth weights and the divisor-bounded
convolution on the complementary group. A scalar at one
may use scale $3/4$. For the modulus take the variable
factor $dpP$ with exponent $\rho=w+v+o(1)$ and the
complementary factor. The required condition on $m$ is
\[
        m<\min\left(\rho-4\delta',\
                  (1/2+\delta'-\rho)/2-2\delta'\right)
\]
with a fixed gap to absorb logarithms. Both entries exceed
$0.1$ with a margin since $1/10+4\delta<w+v<0.13$
with gaps. The parameter for the saving in that proposition
may be taken large enough for both the derivative bounds
and the divisor weight. This gives the desired estimate
for the remaining boxes.

\subsect{Prime powers}
Summing over the subdivisions, restoring the weights
and the grid proves \eqref{eq:prime} for $\Lambda$.
For $k=2,3$ a reduced class has at most
$(2k)^{1+\omega(\ell)}=X^{o(1)}$ $k$-th roots modulo
$\ell$ by the unit groups at prime powers, where
$\omega$ counts the distinct prime divisors.
Thus the contribution of squares and cubes in the summed
discrepancies, including the means, is
$O((\sqrt X+Y)X^{o(1)})$.
For $k\ge4$ even the trivial bound $O(YX^{1/4}\cL^2)$
suffices. Partial summation over the remaining weighted
primes preserves the two maxima. This completes the proof
of Theorem~\ref{th:family}.

\section{How many moduli meet the conditions?}\label{sec:density}

We prove Theorem~\ref{th:density}. First fix any
$0<\delta<1/674$. The limiting choice
$\alpha=6\delta,\ \gamma=12\delta$ gives
$17v+31\delta=337\delta<1/2$. We can increase each of
$\alpha,\gamma$ slightly and still have $v<24\delta$.
The interval \eqref{eq:third} has positive length since
$(6\alpha+4\gamma)/5>7\delta$. Take $d$ prime and choose
small disjoint intervals about the three exponents inside
the permitted ranges. For small enough $\eta$ this gives
a subfamily. The mean number of such triples of distinct
prime divisors of an integer in $(cY,Y]$ tends to the product
of the three logarithms of the ratios of the endpoints
of these intervals. Indeed the proportion of multiples of
their product $P$ is $1/P+O_c(1/Y)$, the sum of the three
upper exponents is less than $1/2$, and Mertens' theorem
applies to each interval. Since every prime used exceeds
a fixed power of $X$, the multiplicity is bounded. This
proves the qualitative assertion.

For the explicit bounds we count by the least eligible
prime in each of several disjoint intervals. We allow
$d$ to be a prime or a product of two primes. The two
cases can be made disjoint with a single extra exclusion.

\subsect{How to select the factors}
Work in units of $10^{-6}$ of the exponent in base $X$.
In this section an interval for a prime $p$ means an
interval for $10^6\log_X p$. Put
\begin{equation}\label{eq:count}
 t=10^6\delta,\quad A=6t+1,\quad B=12t+1,\quad
 V=\min\left(24t,\left\lfloor\frac{499999-31t}{17}\right\rfloor\right).
\end{equation}
For each column of \eqref{eq:table} take the least prime
divisors of $\ell$ in $[A,V-B]$ and $[B,V-A]$, respectively.
Denote their coordinates by $x,y$. Require the point to
belong to the triangle
\[
           \mathcal T=\{x\ge A,\ y\ge B,\ x+y\le V\}.
\]
Define two affine functions on the triangle,
\[
   l=100000+4t-x-y+1,\qquad
   h=100000-3t+(x-y)/5-1,\qquad C=\min l,\quad D=\max h.
\]
We require the coordinate $z$ of $d$ to satisfy $l\le z\le h$.
These tests imply \eqref{eq:pair} and \eqref{eq:third} with
the specified margin $10^{-6}$.

\begin{enumerate}
\item If $\ell$ has a prime divisor in $[C,D]$, take the
least one for $d$ and test its coordinate $z$.
\item Otherwise take the least prime divisor in $[21000,37800]$,
with coordinate $r$. Split that interval into three equal
parts of length $5600$, assigning internal boundaries to
the part on the right. Let $b$ be the right endpoint of
the part containing $r$. Take the least prime divisor in
$[C-b,D-21000]$, with coordinate $s$. For $d$ use the
product of these last two primes and test $z=r+s$.
\end{enumerate}
An absent required prime or a failed test ends the procedure
without a count. In the second case any $s$ with
$l\le r+s\le h$ is in the indicated interval for $s$.
In all six columns one checks
\begin{equation}\label{eq:disjoint}
 V-B<B,\quad V-A<21000,\quad 37800<C-37800,\quad
 D-21000<C,\quad V+4D<500000.
\end{equation}
Thus the roles are disjoint, and the selection is unique.

\subsect{Counting exclusions}
There are four regions. In the first the coordinates
are $x,y,z$, with $(x,y)\in\mathcal T$ and $l\le z\le h$.
In each of the other three they are $x,y,r,s$, with
$(x,y)\in\mathcal T$, $r$ in the designated part and
$l\le r+s\le h$. Write $P$ for the product of the
\emph{coordinates} and define $K$ by
\begin{equation}\label{eq:K}
 \begin{array}{c|c|c}
 &P&K\\ \hline
 \text{prime}&xyz&1/(ABC)\\
 \text{two primes}&xyrs&D/(ABC\cdot21000(C-b)).
 \end{array}
\end{equation}
For any proposed tuple of actual prime divisors, let $j$
count the distinct prime divisors that prevent the tuple
from being chosen. For instance, in the second case they
are the primes earlier than the specified choices in
$[A,V-B]$, $[B,V-A]$, $[21000,37800]$ and $[C-b,D-21000]$,
together with all primes in $[C,D]$. The third of these
four intervals starts at $21000$ even if $r$ is in the
last part. In both cases the sum of the logarithms of the
ratios of upper to lower endpoints of the forbidden
intervals is $\log(KP)$.

Apply the pointwise inequality
\[
             \ind_{j=0}\ge1-j+\binom j2-\binom j3 .
\]
The lower density is at least the sum over the four regions
of the integrals, with respect to Lebesgue measure, of
\begin{equation}\label{eq:integrand}
           \frac{P_3(\log(KP))}{P},\qquad
           P_3(u)=1-u+\frac{u^2}2-\frac{u^3}6 .
\end{equation}
Indeed, after adding up to three distinct forbidden primes
the product of all selected primes is at most
$X^{(V+4D)10^{-6}}$. The total error from counting multiples
is $o(1)$ in the proportion by \eqref{eq:disjoint}, since
each product of at most seven distinct primes has a bounded
number of orderings. By Mertens' theorem, the reciprocal
prime measures in the scaled coordinates converge on each
of these fixed intervals to $\dd x/x$. The same applies
to the product measures on our domains with moving
intervals since the boundaries have measure zero.
Repeated primes among the extra selections have negligible
reciprocal mass by the convergent sum of inverse squares.
For $i$ forbidden primes we obtain $(\log(KP))^i/i!$.
This proves \eqref{eq:integrand}. The use of least divisors
and the exclusion of $[C,D]$ in the second case ensure
that this lower bound counts moduli without multiplicity.

\subsect{One evaluation per region}
Throughout these regions $0\le \log(KP)\le2$. For the
upper bound use $xy\le V^2/4$, $rs\le D^2/4$ and check
\begin{equation}\label{eq:Dmax}
       \frac{V^2D}{4ABC}<e^2,\qquad
       \frac{V^2 D^3}{16ABC\cdot21000(C-37800)}<e^2 .
\end{equation}
The function $e^{-u}P_3(u)$ is decreasing and convex
on $[0,2]$. In fact its negative first derivative and
its second derivative, multiplied by $e^u$, are
$2-2u+u^2-u^3/6$ and $4-4u+3u^2/2-u^3/6$,
both at least $2/3$ there. Since $\log(KP)$ is concave
in the coordinates, \eqref{eq:integrand} is convex.
Jensen's inequality gives a lower bound equal to the
volume times the value at the centroid.

Write $\langle g\rangle$ for the mean on $\mathcal T$
with uniform area measure. With $F=h-l$, the first
volume and centroid are
\[
 U=\frac{(V-A-B)^2}2\langle F\rangle,\qquad
 (x_0,y_0,z_0)=\frac{(\langle xF\rangle,\langle yF\rangle,
                           \langle(h+l)F\rangle/2)}{\langle F\rangle}.
\]
For the part ending at $b$, use $5600U$ and
$(x_0,y_0,r_0,z_0-r_0)$ with $r_0=b-2800$.
This follows by the change of variables $s=z-r$.
To evaluate a mean of two affine factors $g,k$ from
their three vertex values use
\[
   \langle g k\rangle=
      \frac{(\sum_i g_i)(\sum_i k_i)+\sum_i g_i k_i}{12}.
\]
Indeed the mean squares and mixed products of distinct
barycentric coordinates are $1/6$ and $1/12$.

\begin{table}[ht]
\centering
\begin{tabular}{rr|rrrr|r}
\toprule
$t$&$V$&prime&$26600$&$32200$&$37800$&$\lfloor10^9 L\rfloor$\\ \midrule
1100&26400&576&1017&1252&1455&20381760\\
1200&27223&482&922&1157&1361&15955527\\
1300&27041&331&750&984&1186&7807108\\
1400&26858&194&592&824&1024&1823135\\
1450&26767&130&518&748&947&309428\\
1480&26712&93&474&705&903&3526\\
\bottomrule
\end{tabular}
\caption{Upper bounds in thousandths for the four logarithms
at the centroids, followed by the scaled lower bound.
The columns for products of two primes are indexed by $b$.}
\label{tab:exact}
\end{table}

Let $P_0$ denote the product of coordinates at a centroid.
In each of the four columns of Table~\ref{tab:exact}
the listed integer $j$ satisfies
\[
                 \sum_{i=0}^{12}\frac{(j/1000)^i}{i!}>KP_0 .
\]
Thus $\log(KP_0)<j/1000$. Since $P_3$ decreases, use
$P_3(j/1000)/P_0$ in the lower bound and multiply by the
corresponding volume. Write $L$ for the sum of these four
rational numbers. The last column gives \eqref{eq:table}.
All entries involve only rational arithmetic, using the
same Taylor lower bound at $2$ in \eqref{eq:Dmax}.
This completes the proof of Theorem~\ref{th:density}.

\subsect{Assistance and verification}
OpenAI Codex (GPT-6) provided substantial assistance with the
mathematical arguments, writing, programming, bibliographic
checks and internal reviews. The accompanying Python file
checks the rational density calculations and some finite
identities and examples. The Lean file checks selected
algebraic identities and inequalities among exponents.
It also verifies the six rational comparisons in
Table~\ref{tab:exact} after clearing denominators.
The analytic estimates and the main theorems are proposed
proofs. They have not been formally verified. No part is
claimed to have been verified and understood by a human.

\newcommand{\hc}[1]{\href{https://hexagonmath.org/#1}{Hexagon #1}}

\end{document}